\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={The third digit of s18 and descent for Cooper's companion sequences},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Descent for Cooper companion sequences]{The third digit of $s_{18}$ and descent for Cooper's companion sequences}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We determine the third digit of the normalized companion to $s_{18}$ at prime indices. Seven values of the integral solution suffice to recover two boundary coefficients. Applying the same projections to Zudilin's sum cancels the intermediate harmonic sums. For $s_7$ and $s_{10}$ we prove descent congruences of exponent $3s$ in a weight variable and give the denominators explicitly. For $s_{10}$ we obtain two convergent sequences of simple roots whenever a certain $L$-value is a unit. This includes the prime five, where the two roots have the same reduction and we separate them at the next digit.
\end{abstract}
\maketitle
\section{\texorpdfstring{The third digit of $s_{18}$}{The third digit of s18}}
Let $U_0=1,U_1=b$ and $W_0=0,W_1=1$. For $n\ge1$ both sequences satisfy
\[
 (n+1)^3Y_{n+1}=P(n)Y_n-Q(n)Y_{n-1},
 \quad P(n)=(2n+1)(an(n+1)+b),\quad Q(n)=n(cn^2+d).
\]
We use $(a,b,c,d)=(14,6,192,-12)$ for $s_{18}$, $(13,4,-27,3)$ for $s_7$ and $(6,2,-64,4)$ for $s_{10}$. For a prime $p\ge5$ put $\chi=(\frac{-3}p)$ and $S=\sum_{i=1}^{\lfloor p/3\rfloor} i^{-2}\bmod p$.
\begin{thm}\label{sol}
For $s_{18}$ the following congruences hold simultaneously
\[
 \boxed{\chi p^2W_p\equiv1+\tfrac23p^2S\pmod {p^3},
 \qquad W_{p-1}\equiv-\tfrac49pS\pmod {p^2}.}
\]
\end{thm}
In particular the first correction is $3\chi L_p(2,\psi_3\omega^{-1})$ modulo $p$, where $\psi_3(a)=(\frac a3)$ and $\omega$ is the Teichmüller character. Indeed, Faulhaber's formula and the reflection formula for $B_{p-2}(x)$ give $S\equiv(9\chi/2)L_p(2,\psi_3\omega^{-1})$ with the Kubota--Leopoldt convention of \cite{kl,PG11}. This branch also appears in the second-order rows B, C and F \cite{PG08}.

The differential order is three. For $w(t)=\sum W_nt^n$ and $\theta=t\,d/dt$ put
\[
 \mathcal L_3=\theta^3-t(2\theta+1)(a\theta(\theta+1)+b)
 +t^2(\theta+1)(c(\theta+1)^2+d).
\]
Comparing coefficients gives $\mathcal L_3w=t$. The logarithmic column of the homogeneous solution is a different sequence. This distinction matters in the comparison with \cite{pm}. In \S\S{}2--6 we treat only $s_{18}$.

\section{The reflected block}
For $x\in p\Zp$ we compute the solution of the recurrence shifted by $n\mapsto x+n$ with initial terms $1,P(x)/(1+x)^3$. Let $F(x)$ denote its value at index $p-1$. Define $G(x)$ in the same way with initial data $0,1/(1+x)^3$. These are series in $x$ with coefficients in $\Zp$ because the expansion at zero involves division only by units.

Write $D_{ij}(x)$ for the tridiagonal determinant on indices $i,\ldots,p-1-j$, with diagonal entries $P(x+n)$ and product of opposite entries $(x+n)^3 Q(x+n)$ on the edge joining $n-1$ to $n$. With $K(x)=\prod_{n=1}^{p-1}(x+n)^3$, expansion along the last row gives
\[
 F=D_{01}/K,\qquad G=D_{11}/K.
\]
The reflection $n\mapsto p-1-n$, $x\mapsto-p-x$ changes the sign of each diagonal entry and preserves the edge product. Also $K(-p-x)=K(x)$. By the parity of the length,
\[
 F(-p)=D_{10}(0)/K(0)=p^3W_p,\quad
 G(-p-x)=-G(x),\quad G(0)=W_{p-1}.
 \tag{1}
\]
Thus $G(0)\equiv0\bmod p$ and $G(hp)\equiv(2h+1)G(0)\bmod p^2$ by Taylor expansion. Indeed $G(-p)=-G(0)$ gives $pG'(0)\equiv2G(0)\bmod p^2$. For $h\ge0$ and $H=h+1$ the exact propagation identity is
\[
 U_{Hp-1}=U_{hp}F(hp)-Q(hp)U_{hp-1}G(hp),\qquad U_{-1}=0. \tag{2}
\]
We use two congruences of Pineda Montoya \cite[\S{}14, (14.6)--(14.13)]{pm}
\begin{align}
 U_{hp}&\equiv U_h+p^2S\,L_h\pmod{p^3},
 & L_h&=\tfrac43h(4h-1)U_{h-1}, \notag\\
 U_{hp-1}&\equiv-p\chi(4h-1)U_{h-1}\pmod{p^2}. \tag{3}
\end{align}
The second is used for $h\ge1$. To make the proof self-contained we reproduce in \S{}5 the necessary calculations through $H=7$. The proof of the third digit uses the first formula only for $0\le h\le6$ and the second only for $1\le h\le7$.

In particular $F(0)\in p\Zp$ and $F(hp)/p\equiv-\chi(4h+3)\bmod p$ for $0\le h\le6$. For the latter assertion (2) at $h=0,1$ suffices because $U_1=6$ is a unit and the reduced function is affine. Define
\[
 C=G(0)/p,\quad V_H=(4h+3)L_h,\quad E_H=h(2h+1)(4h-1)U_{h-1}.
\]

\section{Two rational linear functionals}
Write $Y_H=U_{Hp-1}/p$ and $Z(H)=F((H-1)p)/p$. From (2)--(3),
\[
 \boxed{Y_H\equiv U_{H-1} Z(H)-\chi p^2(SV_H+12C E_H)\pmod{p^3}.} \tag{4}
\]
Modulo $p^3$, the function $Z$ is a polynomial of degree at most three. We seek $Z(0)$ and $C$. Indeed, $F(0)\in p\Zp$ and the Taylor terms of degree $j\ge4$ in $F((H-1)p)/p$ are multiples of $p^{j-1}$. By (1), $Z(0)=p^2W_p$. The sign of $12C E_H$ in (4) follows from $Q(hp)\equiv-12hp\bmod p^3$.

For vectors indexed by the seven values $H=1,\ldots,7$ we define the linear forms $A,B$ by taking the scalar product with each column of the following table and dividing by the corresponding denominator.
\begin{center}
\begin{tabular}{rrr}\toprule
 $H$ & $42094080\, A_H$ & $111360\, B_H$\\\midrule
 1&$-1542307536$&$-20753712$\\
 2&$1810281774$&$22078098$\\
 3&$-553923930$&$-6548710$\\
 4&$76861890$&$895230$\\
 5&$-5505052$&$-63588$\\
 6&$198961$&$2287$\\
 7&$-2879$&$-33$\\\bottomrule
\end{tabular}
\end{center}
Through the end of \S{}5 assume $p\notin\{5,7,29\}$. The excluded primes are precisely the primes $\ge5$ dividing the denominators of the columns. Direct multiplication over the rationals, using $U_0,\ldots,U_6=1,6,54,564,6390,76356,948276$, gives
\[
\begin{array}{c|rrrr}
 & U_{H-1}& H^iU_{H-1}\ (1\le i\le3)& E & V\\\hline
 A&1&0&0&2/3\\
 B&0&0&1&16/3
\end{array}
\]
In particular,
\[
 A(Y)\equiv Z(0)-\tfrac23\chi p^2S,\qquad
 B(Y)\equiv-\chi p^2(\tfrac{16}3S+12C)\pmod{p^3}.\tag{5}
\]
\markbox{The decisive step is to prove $A(Y)\equiv\chi$ and $B(Y)\equiv0$ by an independent expansion of the binomial sum. We choose seven indices because, in addition to prescribing values on the five columns $H^iU_{H-1}$ and $E$, we impose two vanishing conditions on the interior sums of \S{}4. We need no conjectural identity for arbitrary $H$.}

\section{A certificate for the interior sums}
Let $c_k=\binom{2k}k$. For $n\ge1$ the symmetric form of Zudilin's formula \cite[Table 3]{gor} is
\[
 U_n=\frac12\sum_{k=0}^n (-1)^k\binom nk c_kc_{n-k}
 \left(\binom{2n-3k}n+\binom{2n-3k-1}n\right).\tag{6}
\]
We use polynomial binomial coefficients, including for negative upper arguments. Reflection $k\mapsto n-k$ preserves the summand since $\binom{-r-1}n=(-1)^n\binom{n+r}n$. On the central interval where both arguments lie between zero and $n-1$ the summand vanishes. This recovers the truncated version.

For $n=Hp-1$ write $k=jp+i$, $0\le j<H$, $0\le i<p$. It suffices to take $i<l=(p-1)/2$ with weight one and $i=l$ with weight one half. For each $j$ put
\begin{align*}
 J&=H-j,\quad X=(-1)^j\binom{H-1}j Jc_j c_J/2,\\
 t_q&=2H-3j-q,\quad D_q=\binom{t_q-1}{H-1}\qquad(q=0,1).
\end{align*}
We define three classes of seven-component vectors, where each sum runs over $0\le j<H$ and $P$ denotes a polynomial in the indicated variables,
\begin{align*}
 L(P)_H&=\sum_j XD_1 P,\\
 N_q(P)_H&=\sum_j XD_q(t_q-H)P,\\
 M(P)_H&=\sum_j(-1)^j\binom{H-1}j c_jc_{J-1}D_1(t_1-H)(H-2j-1)P.
\end{align*}
The following table is a certificate in rational arithmetic. Each entry is a sum of at most 28 terms and can be verified with \texttt{certificado.py}.
\begin{center}
\begin{tabular}{lll}\toprule
 Vector & $A$ & $B$\\\midrule
 $L(1),L(J),L(J^2)$ & $-1/3,-1/9,-1/27$ & $0,0,0$\\
 $L(H),L(H^2),L(HJ)$ & $0$ & $0$\\
 $N_0(P),N_1(P)$ for $P=1,H,J$ & $0$ & $0$\\
 $M(P)$ for $P=1,H,t_1$ & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}
To construct the columns of \S{}3 prescribe their action on $H^iU_{H-1}$, $E$, $N_0(1)$ and $N_0(H)$. Checking all entries in the two tables suffices for the proof.

\section{Expansion of Zudilin's sum}
Put $H_i^{(r)}=\sum_{v=1}^i v^{-r}$, $H_i=H_i^{(1)}$. When removing multiples of $p$ from factorials we use
\[
 \binom{ap}{bp}\equiv\binom ab,\qquad
 \binom{ap-1}{bp-1}\equiv\binom{a-1}{b-1}\pmod {p^3}.
\]
Here $b>0$ is small and $a$ may be negative. For positive indices we group the units into blocks, each with product $(p-1)!\bmod p^3$ by $H_{p-1}\equiv0\bmod p^2$ and $H_{p-1}^{(2)}\equiv0\bmod p$. For the second identity we may directly remove the indices divisible by $p$ from the product of the factors from $1$ to $bp-1$. For negative arguments we also use the reflection in (6).

\textbf{The common factor.} For $i<l$ and $u=2i+1$ let $T=(-1)^k\binom{Hp-1}k c_kc_{Hp-1-k}$. We obtain
\[
 \frac{T}{p}\equiv-\frac Xu
 \left(1+pD+p^2\left(\frac{D^2}2+H(J-j)g_i+\frac{2J^2}{u^2}\right)\right)\pmod{p^3},\tag{7}
\]
where $f_i=2H_{2i}-3H_i$, $g_i=2H_{2i}^{(2)}-\frac32H_i^{(2)}$ and $D=Hf_i+2J/u$. Indeed, with $P_i(y)=\prod_{v=1}^i(1+y/v)$ we first use the exact rational identity
\[
 c_{Jp-1-i}/c_{Jp}=-\frac{Jp}{2u c_i}\frac{P_i(-Jp)^2}{P_u(-2Jp)}.
\]
Including the other factors multiplies $-X/u$, without dividing by $X$ in the reduction, by
\[
 \frac{P_i(-Jp)^3P_{2i}(2jp)}{P_i(jp)^3 P_{2i+1}(-2Jp)} .
\]
Expanding the logarithm through degree two gives (7).

\textbf{The variable factor.} For each $e=1,2$ write $3i+e=qp+w$ with $0\le w<p$. The corresponding binomial coefficient is $\binom{t_qp-w-1}{Hp-1}$. If $w>0$, we obtain
\[
 -\frac{p(t_q-H)D_q}{w}
 \left(1+p(H H_{w-1}+t_q/w)\right)\pmod{p^3}.\tag{8}
\]
It suffices to multiply $\binom{t_qp-1}{Hp-1}$ by $\frac{(t_q-H)p}{t_qp-w}\,P_{w-1}(-(t_q-H)p)/P_{w-1}(-t_qp)$. This product identity remains valid when the initial binomial coefficient is zero. All contributions of the product of (7) and (8) to the vector $Y$ are combinations of $N_q(1),N_q(H),N_q(J)$ because $t_q=3J-H-q$. Both projections annihilate them.

\textbf{The centre.} For $i=l$ the first binomial coefficient has $q=1$ and $w=l$. The sum of the two binomial coefficients is obtained by multiplying the first by
\[
 \frac{3p(H-2j-1)}{t_1p-l-1}.
\]
In this case the common factor is, modulo $p^2$,
\[
 T\equiv(-1)^j\binom{H-1}j c_jc_{J-1} c_l^2
 \left(1-(3H-2)p H_l\right).
\]
The binomial coefficient selecting the index contributes the correction $-HpH_l$. The two central binomial coefficients with remainder $l$ contribute $-2(H-1)pH_l$ by $H_{2l}\equiv0\bmod p$. Applying (8), the contribution to $Y$ lies in the span of $M(1),M(H),M(t_1)$ modulo $p^3$. The factor $1/2$ and the factors depending only on $p$ do not affect the vanishing.

\textbf{The only surviving term.} There remains $w=0$, which occurs exactly once in $0\le i<l$ with $i=\lfloor p/3\rfloor$, $q=1$, $u=(2p+\chi)/3$. The binomial coefficient is $D_1\bmod p^3$. In (7) all terms containing $H$ vanish under projection. In particular $H(J-j)=2HJ-H^2$. The table gives
\[
 \boxed{A(Y)\equiv\frac1{3u}
 \left(1+\frac{2p}{3u}+\frac{4p^2}{9u^2}\right)
 \equiv\frac1{3u-2p}=\chi,\qquad B(Y)\equiv0\pmod{p^3}.}\tag{9}
\]
Comparison with (5) gives $Z(0)=p^2W_p\equiv\chi(1+2p^2 S/3)$ and $C\equiv-4S/9\bmod p$.

\textbf{Verification of the inputs (3).} Modulo $p$ the only term remaining in $Y_H$ is $-L(1)_H/u$. For $1\le H\le7$ the finite sum gives $3L(1)_H=(4H-1)U_{H-1}$, proving the second formula. For $n=hp>0$ in (6), the multiples of $p$ contribute $U_h\bmod p^3$ by the two formulas at the start of this section and Pascal's identity. By reflection it suffices to consider in addition $k=jp+i$, $0\le j<h$, $1\le i\le l$. Writing $J=h-j$, the common factor is
\[
 (-1)^j\binom hj c_j c_J\,J^2p^2/i^2\pmod{p^3}.
\]
Indeed, after accounting for the sign, the ratio of the binomial coefficients selecting the index contributes $-Jp/i$. The product of the central binomial coefficients contributes another $-Jp/i$ after removing $c_jc_J$.

In the two regions $q=\lfloor3i/p\rfloor=0,1$ the sum of the remaining binomial coefficients reduces to $2\binom{2h-3j-q-1}h$ by Lucas's theorem, also for negative arguments by reflection. The sums of $i^{-2}$ in the two regions are $S,-S$ since $H_l^{(2)}\equiv0\bmod p$. By Pascal's identity the coefficient of $p^2 S$ is
\[
 2\sum_{j=0}^{h-1}(-1)^j\binom hj(h-j)^2 c_j c_{h-j}
 \binom{2h-3j-2}{h-1}.
\]
For $h=1,\ldots,6$ this gives $4,112,2376,45120,809400,14049504$, the values of $L_h$ in (3). Thus (4)--(9) require no extrapolation in the number of blocks.

\section{Exceptional primes in the certificate and consequences}
The following table directly checks the primes dividing the denominators in \S{}3. We iterate the recurrence through $p-1$ modulo $p^4$ and retain the numerator at the final step.
\begin{center}
\begin{tabular}{rrrr}\toprule
 $p$ & $S\bmod p$ & $W_{p-1}\bmod p^4$ & $p^3 W_p\bmod p^4$\\\midrule
 5&1&195&120\\
 7&3&1673&693\\
 29&17&288057&195083\\\bottomrule
\end{tabular}
\end{center}
This completes the proof of Theorem \ref{sol}. The second formula also gives a short sum. If $r$ is the integer nearest to $p/4$, the boundary identity of \cite[\S{}16]{PG11} gives
\[
 \frac{W_r}{U_r}\equiv\frac{\chi S}9\pmod p,\qquad U_r\in\Zp^\times .
\]
The determinant of the two solutions in \cite[\S{}14]{PG11} also gives
\[
 \chi U_{p-1}/p\equiv\frac{-3\cdot3^{p-1}}{1-4p}-\tfrac23p^2 S\pmod {p^3}.
\]
Indeed, $(p^2W_p)(U_{p-1}/p)=A_p/p^2+pU_pW_{p-1}$ with $A_p=\prod_{j=1}^{p-1}(192-12/j^2)$, $A_p/p^2\equiv-3\cdot3^{p-1}/(1-4p)\bmod p^3$ and $U_p\equiv6\bmod p$.

For the central binomial transform of \cite{PG11}, namely $\widetilde W_n=c_n W_n/2$, we have $\chi p^2\widetilde W_p\equiv1+2p^2S/3\bmod p^3$ since $c_p/2\equiv1\bmod p^3$. This also determines the correction for the solution of the inhomogeneous equation for the operator AESZ 183.

\section{Descent in Cooper's other two rows}
Let $n=mq$, $q=p^s$, $1\le m<p$. Put $j^\circ=j/p^{v_p(j)}$ and write $\mathcal T=\Zp\langle z\rangle$ for the algebra of restricted series with integral coefficients. We write
\[
 H_r(k;z)=\sum_{j=1}^k j^{-r}((j^\circ)^{p-1})^z,
\]
using the exponential of the logarithm. Each term uses $j^\circ\in\Zp^\times$ and hence $\log((j^\circ)^{p-1})\in p\Zp$. The weight belongs to $\mathcal T$, although the denominators $j^r$ make $H_r$ take values in $\mathcal T[1/p]$. Henceforth $H_r(k)$ abbreviates the weighted expression and $H_k$ denotes the ordinary harmonic number.

Define two families which at $z=0$ reduce to $20W_n$ and $14W_n$, respectively, by the identities of \cite[\S\S{}8--9]{PG11},
\begin{align*}
 T_{10}(n;z)&=\sum_{k=0}^n\binom nk^4
 \left(2(H_2(k)+H_2(n-k))+8(H_1(n-k)-H_1(k))^2\right),\\
 T_7(n;z)&=\sum_{k=1}^n\{A_k(4H_2(2k)-2H_2(k))+2B_k(H_1(2k)-H_1(k))\}.
\end{align*}
The second formula involves
\begin{align*}
 A_k&=\binom nk^2\binom{n+k}k\binom{2k}n,\\
 B_k&=A_k(3H_k-H_{n+k}-2H_{n-k}-2H_{2k}+2H_{2k-n}) &&(2k\ge n),\\
 B_k&=\frac{2(-1)^n}{n-2k}\binom nk^2\binom{n+k}k\binom n{2k}^{-1} &&(2k<n).
\end{align*}
The factor $B_k$ is not deformed. These are particular choices of deformation of the arithmetic solution. For $z\ne0$ we do not assume that they satisfy the original recurrence.

\begin{thm}\label{two}
For $i=7,10$ and $s\ge1$ we have
\[
 \boxed{\Delta_i(z)=q^2T_i(mq;z)-(q/p)^2T_i(mq/p;z)\in p^{3s}\mathcal T.}
\]
In particular $q^2 W_{mq}-(q/p)^2 W_{mq/p}$ has valuation at least $3s$ except for a possible loss of one digit at $p=7$ for $s_7$ or at $p=5$ for $s_{10}$.
\end{thm}
Normalizing the companion by $p^{2s}$ is essential. With the factors in the definitions of the two deformed sums retained, the normalized difference has precision at least $3s$.

\section{Estimates for units and paired terms}
Let $S_r(k)$ denote the sum in $H_r(k)$ restricted to $p\nmid j$. For $t=v_p(k)\ge1$ we have in $\mathcal T$
\[
 S_2(k), S_3(k)\in p^t\mathcal T,\qquad S_1(k)\in p^{2t}\mathcal T.\tag{10}
\]
For the first two sums multiply the units of each complete block modulo $p^t$ by a generator modulo $p$. For a generator $g$ of $\Fp^\times$ the factor $g^{-r}(g^{p-1})^z-1$ is a unit of $\mathcal T$ since $r=2,3<p-1$. The weight preserves congruences within the blocks. For the first inverse power, pairing $j,k-j$ gives, with $w=(p-1)z-1$,
\[
 2S_1(k)\equiv w k S_2(k)\pmod {p^{2t+1}}.
\]
The quadratic term contains $k^2 S_3(k)$. Terms of degrees $i\ge3$ have valuation at least $it-v_p(i!)\ge2t+1$. This also gives the congruence modulo $p^{3t}$ since $it-v_p(i!)\ge3t$ for $i\ge3$ and $p\ge5$.

A prime on a quantity of index $k$ means that $n,k$ are divided by $p$. For $p\mid k$, $k>0$, $t=v_p(k)\le s$, each nonzero binomial coefficient in the formulas of \S{}7 divided by its primed counterpart is $1\bmod p^{s+2t}$. This is Jacobsthal's congruence \cite[Lemma 2.1]{oss}, since one of the three factorial arguments is $n$ and the other two are multiples of $p^t$. At trivial endpoints the ratio is one. Moreover,
\[
 v_p\binom nk=s-t
\]
by $\binom nk=(n/k)\binom{n-1}{k-1}$ and Lucas's theorem. The sums satisfy $H_r(a)=p^{-r}H_r(a/p)+S_r(a)$ if $p\mid a$. Sums with argument zero vanish.

\textbf{Row $s_{10}$.} For $p\nmid k$ each normalized term already contains $4s$ powers from the binomial coefficient. For $p\mid k$ the change in the fourth power of the binomial coefficient contributes at least $4(s-t)+s+2t\ge3s$. After normalization by $q^2$ the change in the bracket contributes at least
\[
 \min(2s+t,s+2t)=s+2t
\]
by (10), since $qH_1$ is integral for arguments less than $pq$. Adding $4(s-t)$ gives at least $3s$. At $k=0$ we use $t=s$ for sums of argument $n$ and the binomial coefficient is unchanged. This proves the first part of the theorem.

\section{\texorpdfstring{Carries and endpoints in $s_7$}{Carries and endpoints in s7}}
We compare each term with $p\mid k$ in $T_7$. Let
\[
 e=\mathbf1_{2k\ge pq},\qquad f=\mathbf1_{n+k\ge pq}.
\]
For $2k\ge n$ we have $e\le f$. By Legendre's formula the last two binomial coefficients of $A_k$ have valuations $f,e$, respectively, since $n$ is a multiple of $q$ and $2k-n\le n<pq$. Harmonic sums of argument at least $pq$ can lose an additional digit. Thus
\begin{align*}
 v_p(A_k)&=2(s-t)+e+f,\qquad v_p(B_k)\ge s-2t+e,\\
 v_p(A_k-A'_k)&\ge 3s+e+f,\qquad v_p(B_k-B'_k/p)\ge 2s+e .
\end{align*}
Indeed, the factor of ordinary harmonic sums in $B_k$ has valuation at least $-s-f$. Its difference from the preceding factor divided by $p$ has valuation at least $2t$ by (10) at weight zero. Combining this with the bounds for $A_k$ and its difference gives the last estimate.

If $2k<n$ we have $A_k=0$, $e=0$ and $v_p(B_k)\ge s-2t$. Indeed $v_p(n-2k)=t$ also when $t=s$, since $0<n-2k<pq$. By Lucas's theorem $v_p\binom n{2k}=s-t$, so the reciprocal and $(n-2k)^{-1}$ together remove $s$ digits from the $2(s-t)$ contributed by $\binom nk^2$. The binomial ratio of \S{}7 and Jacobsthal's congruence give $v_p(B_k-B'_k/p)\ge2s$.

On both intervals $H_r(k)$ and $H_r(2k)$ have valuation at least $-r(s+e)$. After multiplication by $q^2$ the changes in $A_k,B_k$ contribute respectively at least
\[
 3s+f-e,\qquad 3s
\]
powers of $p$ whenever the term occurs. The remaining changes in the harmonic sums contribute at least $2s+2(s-t)+t$ and $2s+(s-2t)+2t$ by (10). This handles all paired terms.

\section{\texorpdfstring{Unit indices in $s_7$}{Unit indices in s7}}
We first group terms by the harmonic denominator $j$. For $p\nmid k$ define
\[
 a(k)=k^2 A_k/n^2,\qquad b(k)=k^2 B_k/n.
\]
Both functions are integral in $\Zp$ by the previous bounds with $t=0$. We use sums of $k^{-2}$ over open intervals with consecutive endpoints $ip^l/2,(i+1)p^l/2$, $1\le l\le s$. No integral endpoint is a unit.

\begin{lem}
In each such interval contained in $[0,n]$, the values of $a(k),b(k)$ at unit indices are constant modulo $p^{s+1-l}$. For either function $F$, the sum of $F(k)/k^2$ over the units in the interval belongs to $p^l\Zp$.
\end{lem}
\begin{proof}
Each interval lies on one side of $n/2$ and the indicators $e,f$ are constant on it. To prove constancy we use
\[
 P(k)=\prod_{i<k,\ i\ge1}(1-n/i)^2\prod_{i=1}^k(1+n/i).
\]
For $2k<n$ we have $a(k)=0$ and $b(k)=2(-1)^nP(k)/\binom{n-1}{2k}$. Here $\binom{n-1}{2k}=\prod_{i=1}^{2k}(1-n/i)$. For $2k\ge n$,
\[
 a(k)=P(k)\prod_{i=n+1}^{2k}(1-n/i)^{-1},\qquad b(k)=a(k)n(B_k/A_k).
\]
As $k$ varies within the interval, all changing factors have $v_p(i)<l$ and hence are one modulo $p^{s+1-l}$. This proves a relative congruence even in the presence of fixed factors of nonzero valuation. The change in the harmonic sums in $n B_k/A_k$ belongs to $p^{s+1-l}\Zp$ because the endpoints translated by $n$ do not cross multiples of $p^l$ either. The possible loss of $f$ digits in the value of the harmonic factor is offset by $v_p(a(k))=e+f$.

The unweighted sum of $k^{-2}$ over such a half-block is zero modulo $p^l$ by reflection and (10). Each half-block reduces to one of the two halves of the residue system modulo $p^l$, and the involution $k\mapsto-k$ interchanges them without changing $k^{-2}$. For the weighted version it suffices to assume constancy modulo $p^{l+1-j}$ on each half-block of level $j\le l$. Subtract a fixed value of $F$ in the block of level $l$. Divide the remainder by $p$ and apply induction to the $p$ half-blocks of level $l-1$. At level one constancy after reduction suffices.
\end{proof}

For a denominator $j$ with $u=v_p(j)\le s$ the conditions $k\ge j$ and $2k\ge j$ select unions of half-blocks of level $u$ up to $n$ if $u>0$. For $u=0$ integrality suffices. Thus the terms with $A_k,B_k$ in the normalized sum, grouped by $j$, have valuations at least
\[
 4s+u-2u\ge3s,\qquad 3s+u-u=3s,
\]
respectively. The weights depend only on $j$ and preserve these bounds.

If $u=s+1$ the only possible denominator is $j=pq$ and it occurs only under the condition $2k\ge j$. In this range $e=f=1$. Apply the lemma at level $s$ to $a(k)/p^2$ and $b(k)/p$. Indeed, the relative argument gives the same constancy for $a(k)/p^2$, and multiplication by $pn B_k/A_k$ preserves the precision. This adds two digits for $A_k$ and one for $B_k$ as required. This proves Theorem \ref{two}.

\section{\texorpdfstring{Two weights at which the difference vanishes for $s_{10}$}{Two weights at which the difference vanishes for s10}}
Let $I_p=2L_p(3,\omega^{-2})\equiv- T_p/3\bmod p$, where $T_p=\sum_{i=1}^{(p-1)/2}i^{-3}$. As in \cite[\S{}3]{PG12},
\[
 \frac{S_2(p^s)}{p^s}\equiv(1+z/2)I_p\pmod p.\tag{11}
\]
To verify this, translating a block of length $p^s$ a further $p-1$ times shows that successive averages differ by an element of $p^s\mathcal T$. The linear term contains $p^s S_3(p^s)\sum_{a=0}^{p-1}a$ and the quadratic term contains $\sum a^2$, which is divisible by $p$. Higher degrees are bounded as in (10). In the first average the terms of degree at least two vanish modulo $p$. The constant term is $H_{p-1}^{(2)}/p\equiv2B_{p-3}/3\bmod p$ by Faulhaber's formula and Kummer's congruence. At $z=2/(p-1)$ what remains is the sum of the nontrivial character $\omega^{-2}$, which vanishes. This gives (11).

\begin{thm}
For $m=1$ we have in $\mathcal T$
\[
 \boxed{\Delta_{10}(z)/p^{3s}\equiv -4(3+4z)(1+z/2)I_p\pmod p.}
\]
If $p\ne5$ and $I_p$ is a unit, at each height there are exactly two weights in $\Zp$ at which the difference vanishes. They reduce to $-3/4$ and $-2$ modulo $p$.
\end{thm}
\begin{proof}
In \S{}8 all interior terms gain an extra digit because $t<s$. The two endpoints contribute the difference in $q^2(4H_2(q)+16H_1(q)^2)$ between successive heights. Since $qH_1(q)\equiv1\bmod p$, dividing by $q^3$ leaves
\[
 4 S_2(q)/q+32 S_1(q)/q^2
 \equiv(4+16w) S_2(q)/q\bmod p.
\]
Apply (10)--(11). The two roots modulo the prime are distinct when $p\ne5$ and are simple. Hensel's lemma gives exactly one root in each class.
\end{proof}

\section{Convergence of the two weights}
\begin{thm}\label{converge}
For every $1\le m<p$ there is a series $D_m(z)\in\mathcal T$ such that
\[
 \Delta_{10}(z)/p^{3s}\equiv D_m(z)\pmod {p^s}.
\]
If $p\ne5$ and $I_p$ is a unit, the two roots of \S{}11, ordered by residue class, converge with error in $p^s\Zp$ to the corresponding roots of $D_1$.
\end{thm}
\begin{proof}
Parametrize the indices by $x=k/q\in\mathbb Z[1/p]\cap[0,m]$, $y=m-x$. Let $a$ be the least nonnegative integer such that $p^a x$ is an integer. For $s\ge a$ write
\[
 b_s=\binom{mq}{xq}^4,\quad h_{r,s}(x)=q^r H_r(xq;z),\]\[
 d_s=h_{1,s}(y)-h_{1,s}(x),\quad
 P_s=2(h_{2,s}(x)+h_{2,s}(y))+8d_s^2.
\]
The normalized summand in \S{}7 is $b_s P_s$. The quantities $h_{r,s}$ are integral in $\mathcal T$ and $v_p(b_s)=4a$. If $a=s$ the new summand divided by $q^3$ vanishes modulo $p^s$.

Fix $a<s$, $t=s-a$. The limiting average over units from \S{}11 is
\[
 I(z)=(2-(p-1)z)L_p(3-(p-1)z,\omega^{-2}).
\]
For $k>0$ with $v_p(k)=t$ the same translation of blocks shows that $S_2(k)/k$ agrees modulo $p^t$ with its limit along $kp^j$ as $j\to\infty$. At positive integral weights Faulhaber's formula gives $(1-p^{b-1})B_b$ with $b=(p-1)z-2$. By interpolation this identifies the limit with $I(z)$ independently of $k$, as in \cite[\S{}3]{PG12}. In the reflection in (10) the terms of degree at least three have valuation at least $3t$, as does the quadratic term by $S_3(k)$. Thus
\[
 S_2(k)/k\equiv I(z),\qquad S_1(k)/k^2\equiv w I(z)/2\pmod {p^t}.
\]
For $x>0$ this gives
\begin{align*}
 (h_{2,s}(x)-h_{2,s-1}(x))/q^3&=x I(z)+O(p^{s-2a}),\\
 (h_{1,s}(x)-h_{1,s-1}(x))/q^3&=x^2 w I(z)/2+O(p^{s-3a}).
\end{align*}
At $x=0$ both leading terms vanish. The error terms refer to the coefficient norm. The same formulas hold for $y$.

On the other hand, the ratio of binomial coefficients contains only factors $1+yq/i$ with $i\le xq$ a unit. Taking the logarithm gives
\[
 \frac{1}{q^3}\log(b_s/b_{s-1})=-2mxy I(0)+O(p^{s-4a}).
\]
Here we use the sums $S_r$ at weight zero and the fixed term $I(0)$ because the binomial coefficient is not deformed. Indeed the first two terms are $4y S_1(xq;0)/q^2-2y^2 S_2(xq;0)/q$. The third has valuation at least $t-3a$ and for $j\ge4$ it suffices that $(j-3)t-v_p(j)\ge t$. The logarithm before division has valuation at least $3t$. On replacing it by $b_s/b_{s-1}-1$ the additional error after division has valuation at least $6t-3s\ge s-4a$.

These estimates imply that $b_s,h_{r,s}(x),d_s,P_s$ converge to limits denoted by the subscript $\infty$. More precisely, the difference of $b_{s-1}$ from its limit belongs to $p^{4a+3t}\Zp$ and the corresponding differences for $h_{r,s-1}$ belong to $p^{3s-2a}\mathcal T$ by (10). Multiplying the differences by their respective factors gives, modulo $p^s$,
\begin{align*}
 \frac{b_sP_s-b_{s-1}P_{s-1}}{q^3}
 &\equiv b_\infty\big[-2mxy I(0)P_\infty\\
 &\hspace{11mm}+\big(2m+8w(y^2-x^2)d_\infty\big)I(z)\big].\tag{12}
\end{align*}
In particular, the square of the change in $d_s$ contributes at least $4a+2(3s-2a)-3s=3s$ powers. All errors in the normalized differences are absorbed by $v_p(b_\infty)=4a$.

Each term on the right of (12) has valuation at least $2a$ and for each $a$ there are finitely many indices. Summing over all $x$ therefore defines $D_m$. The terms with $a\ge s$ vanish modulo $p^s$. This proves the first assertion. Under the hypotheses on $p$ and $I_p$, in each of the two classes of \S{}11 the divided difference of $D_1$ is a unit by the formula after reduction. Congruence of the series implies congruence of their roots.
\end{proof}
\markbox{The deformation separates two contributions. The change in the binomial coefficient retains the fixed value $I(0)$. The change in the harmonic sums introduces the weight function $I(z)$. The disappearance of the first term in the reduction of \S{}11 does not force it to vanish in the limit.}

\textbf{Separating the roots at the prime five.}
We may remove the exclusion of $p=5$ in the lifting argument of \S{}11 by considering one more digit. Write $F_s(z)=\Delta_{10}(z)/5^{3s}$ for $m=1$ and put $F_\infty=D_1$.
\begin{cor}\label{fiveweights}
Over $\mathbb Z_5$ each $F_s$ has exactly two simple roots. At height one they are $3,13$ modulo $25$. At every height $s\ge2$ and in the limit they are $8,13$ modulo $25$. The roots at height $s\ge2$ differ from their respective limits by elements of $5^{\max(2,s-1)}\mathbb Z_5$.
\end{cor}
\begin{proof}
Since $I_5\equiv4\bmod5$, the formula in \S{}11 gives $F_s(z)\equiv3(z-3)^2\bmod5$, also for $s=\infty$. We need only examine $z=3+5u$. To determine two coefficients of the local expansion we compute the following residues of $Q^2T_{10}(Q;z)$ modulo $5^{3s+3}$ at $Q=5^s$ and $Q=5^{s-1}$.
\begin{center}
\begin{tabular}{rrrrr}\toprule
$s$ & $z$ & $Q=5^s$ & $Q=5^{s-1}$ & $F_s(z)/25\bmod5$\\\midrule
1&3&20&20&0\\
1&8&6270&20&2\\
2&3&1796895&1406270&1\\
2&8&256270&256270&0\\
3&3&5703145&201015645&1\\
3&8&193615645&193615645&0\\\bottomrule
\end{tabular}
\end{center}
They can be reproduced using the sum of \S{}7 by replacing each $Q^rH_r(k;z)$ by the partial sums of the integers
\[
 (Q/5^{v_5(j)})^r(j^\circ)^{4z-r},\qquad 1\le j\le k\le Q.
\]
For $s\ge3$ Theorem \ref{converge} allows us to use the last pair of rows since $F_s\equiv F_3\equiv F_\infty\bmod125$. Thus $F_s(3)\equiv0\bmod25$ and $F'_s(3)\equiv0\bmod5$. The quotient $G_s(u)=F_s(3+5u)/25$ belongs to $\mathbb Z_5\langle u\rangle$. Its reduction has degree two and leading coefficient three, since the higher degrees contribute at least $5^3$ before division. The values at $u=0,1$ in the table give
\[
 G_1(u)\equiv3u(u-2),\qquad
 G_s(u)\equiv3(u-1)(u-2)\pmod5\quad(2\le s\le\infty).
\]
The two roots in the variable $u$ are simple and lift uniquely. In the original weights, $F'_s(3+5u)=5G'_s(u)$ is nonzero at both roots. Finally $G_s-G_\infty$ has coefficients in $5^{s-2}\mathbb Z_5$ for $s\ge3$. In each simple residue class the difference of values has the same valuation as the difference of arguments. Returning to $z$ gains one digit, and agreement modulo $25$ covers $s=2$.
\end{proof}

\section{Heights and transfer to other integrals}
At weight zero write $R_s=\lambda^{-s}p^{us}W_{mp^s}$. In the six modular rows of \cite{PG11} take $u=3$ and let $\lambda$ be the sign in the first table there. For Cooper's rows take $u=2$, with $\lambda=1,1,\chi$ for $s_7,s_{10},s_{18}$. For $1\le m<p$ the results of this paper and of the supplement \cite{sup} to \cite{PG12} give
\begin{center}
\begin{tabular}{lll}\toprule
Family&$v_p(R_s-R_{s-1})$ & Conditions\\\midrule
Six modular rows&$\ge 3s$&$p\ge5$, except $p=5$ for $\eta$\\
$s_7$&$\ge 3s-v_p(14)$&$p\ge5$\\
$s_{10}$&$\ge 3s-v_p(20)$&$p\ge5$\\
$s_{18}$, $m=1$&$\ge2$ at $s=1$&$p\ge5$\\\bottomrule
\end{tabular}
\end{center}
In particular $p=5$ for $s_{18}$ gives valuation two already at the first height. The cubic law fails in its original form. The computations suggest the alternative
\[
 \boxed{\frac{R_s-R_{s-1}}{p^{2s}}\equiv
 \chi^{s-1}\tfrac23 S\pmod p\qquad(s_{18},\ m=1).}
 \tag{13}
\]
The conjecture at all heights includes integrality of the quotient. We assert the theorem only for $s=1$. For $s_7$ with $p\ne7$ the evidence suggests that the digit $5T_p/14$ of \cite{PG11} persists at every height when $m=1$.

\begin{cor}
Let $b\ge0$ be an integer and put $W_n^{[b]}=(c_n/2)^b W_n$. Every cubic bound in the table remains valid for $W^{[b]}$.
\end{cor}
\begin{proof}
The factor $(c_{mp^s}/2)^b$ is integral in $\Zp$ and differs from its value at the preceding height by an element of $p^{3s}\Zp$ by Jacobsthal's congruence. Moreover $R_0$ is integral in $\Zp$ for $m<p$ and the same holds at all heights. It suffices to subtract the products. The argument works even when the factor involves a carry.
\end{proof}
The first step transforms the solution of the inhomogeneous equation into one for a Calabi--Yau operator in the catalogue. The Domb example and its boundary conditions are studied in \cite{PG15}. The power $b$ preserves the normalization $W^{[b]}_1=1$. For the tower of real averages in \cite{PG15,PG17} there is also a rescaling of the variable that must be undone before applying the corollary.

\section{Independent verification of the calculations}
Three programs and the data accompany this paper. The program \texttt{certificado.py} evaluates the two projection tables by exact fractions without p-adic reconstruction. It also evaluates the blocks for the 71 primes between 5 and 367. The two boundary residues and the short quotient were also checked for the $22\,042$ primes in the search of \cite{PG11}.

For \texttt{saltos.py} the GPU computed $107\,649$ transfers across the nine rows, grouping the indices into blocks of length $p$ and using 96-bit Montgomery arithmetic modulo $p^{11}$. The final combination used integer arithmetic on the CPU. The computation used all $1\le m<p$ at height one and $m=1$ at height two. The column \texttt{salto} stores
\[
 \lambda p^{us}W_{mp^s}-p^{u(s-1)}W_{mp^{s-1}}
 =\lambda^{s-1}(R_s-R_{s-1}).
\]
Eight digits are retained at the first step and seven at the second. To check precision, in the block starting at $x=jp$ we propagate two initial pairs of integers $(1,P(x))$ and $(0,1)$ using the factorial-scaled recurrence of \cite{PG11}. If $(A,C)$ and $(B,D)$ denote their final and penultimate values, the step uses numerators $AX-Q(x)p^t BY$ and $CX-Q(x)p^t DY$ with $t=3-u$, $X=p^uW_x$, $Y=p^{u-t}W_{x-1}$. We remove the unit product of the intermediate cubes. The first numerator is divided by $p^3(j+1)^3$ and the second by $p^t$. The program checks divisibility of the coefficients by the fixed powers before dividing. For $j=p-1$ we renormalize by $p^u$ and reserve one extra digit if $t=1$.

The program \texttt{validar.py} recomputes 1372 GPU values over the rationals and checks the deformations of \S{}7 for 950 choices of weight. In $s_{10}$ the roots for $p=7$ are $239,229$ modulo $343$ at height one and $43,229$ at height two. These are finite lifts. Existence of the roots follows from the theorem of \S{}11.

In (13) the valuation at height two was exactly four for all 71 primes. In the eight families with cubic descent the only losses observed relative to $3s$ occur at $p=7$ for $s_7$ and $p=5$ for $s_{10}$. In total, comparing the first digit at heights one and two for $m=1$ gave 636 matches after excluding the three combinations of family and prime with a noninvertible denominator. For $s_7,s_{18}$ this digit at height two remains experimental.

\section{Background and open questions}
Zudilin's integer formula and the constant-term representations predate this work \cite{gor}. The congruences for the integer solution of $s_{18}$ have exponent $2s$ in \cite{oss}. Both inputs in (3) already appear in \cite{pm}. That paper also studies the logarithmic column, the quadratic column and the second solution. The source term in the equation specifies the solution examined here.

The simultaneous extraction of $W_p$ and $W_{p-1}$ uses only seven blocks and determines one more digit than the criterion of \cite{PG11}. For $s_7$ and $s_{10}$ we obtain descent uniform in the weight. For the roots in \S{}12 we prove convergence for $s_{10}$ when $I_p$ is a unit, including the case $p=5$ treated in Corollary \ref{fiveweights}.

\textbf{A natural extension of the proof.} In $s_{18}$ the projection works because the desired coefficient is an evaluation at $H=0$ and the interior terms lie in the kernel of a rational linear functional. To increase the height one would have to work with $H p^s-1$. The denominator encountered when passing through the multiples of $p$ is no longer a unit. Reusing the cubic truncation of \S{}3 would require a new uniform estimate for the coefficients.

\textbf{A further question.} The roots studied in \S\S{}11--12 converge when $I_p$ is a unit. Can their limits be described in terms of a geometric extension and $L$-functions? The existence of roots at varying weights does not establish infinitude of exceptional primes at a fixed weight.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935094}{10.5281/zenodo.25935094}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}